%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{graphicx}
\usepackage{hyperref}

\theoremstyle{remark}

\title{Classical local algorithms above QAOA for Max-$k$-Cut\\and Max-$q$-XORSAT}
\author{Sebastian Senge\\Independent Researcher}
\date{12 November 2026}

\begin{document}
\maketitle

\begin{abstract}
On $d$-regular graphs of girth at least $2R+2$, a local algorithm of radius $R$ has the same expected cut fraction on every graph, its value on the $d$-regular tree. We compare classical and quantum local algorithms of equal radius with the values of QAOA reported in [1], which overtake the best classical values of [1] at moderate girth.\\
Max-3-Cut on 4-regular graphs: a classical colour-vector dynamics trained on the tree is above QAOA at every girth from 6 to 22, and above every value of [1] from girth 10 on, for example $0.9848$ against $0.980$ at girth 22. On 6- and 8-regular graphs the same holds from girth 6 to 16 and 10 to 16, and from girth 6 to 14 and 10 to 14.\\
Max-Cut on $d$-regular graphs, $d \in \{4, 6, 8, 10, 40\}$: a classical local algorithm is above QAOA at every girth from 4 to 30 of [1], and for $d = 20$ and $30$ from girth 4 to 26 and to 24.\\
Max-3-Cut on 6- and 8-regular graphs and Max-4-Cut on 8-regular graphs: the Local Vector algorithm of [1] followed by one round of local recolouring is above every value of [1] from girth 14 (16 for Max-3-Cut on 8-regular graphs) up to the largest girth listed there, 22 for Max-3-Cut and 18 for Max-4-Cut.\\
In the limit of infinite degree, the colour-vector dynamics is above QAOA at every depth computed in [1], for Max-Cut, Max-3-Cut and Max-4-Cut, provided a standard single-site description of the limit holds; for Max-3-Cut its coefficient of $1/\sqrt d$ reaches $0.831$ at depth 12, against at most $0.814$ for QAOA up to depth 19.\\
QAOA at depth $p-1$, measured and followed by one classical round, is above QAOA at depth $p$ in every case computed.\\
Max-$q$-XORSAT on regular hypergraphs in the limit of infinite degree: a classical local message-passing algorithm is above QAOA at every depth from 1 to 14 for $q = 3, 4$, from 2 to 14 for $q = 5$, and from 8 to 12 for $q = 6$, under the same kind of single-site description; at $p = 14$ the coefficients are $0.6937$ and $0.6361$ against $0.6422$ and $0.6128$ for $q = 3, 4$.\\
The classical values on finite trees are lower bounds at confidence $1-10^{-4}$ from fresh random samples of the tree; the quantum values are exact tree contractions.
\end{abstract}

\section{Introduction}

Max-$k$-Cut asks for a colouring of the vertices with $k$ colours that leaves as many edges as possible with two different colours. A local algorithm of radius $R$ decides the colour of a vertex from the part of the graph within distance $R$, together with independent random seeds. On a $d$-regular graph of girth at least $2R + 2$ the radius-$R$ neighbourhood of every edge is the same tree, so the expected cut fraction equals one number, the tree value, on every such graph [3, 5]. This makes local algorithms the natural setting for a fair comparison of quantum and classical methods: QAOA at depth $p$ has radius $p$, and a classical algorithm of radius $p$ is compared at the same girth $2p + 2$.

Reference [1] computes the tree values of QAOA with the mixer that reflects about the uniform superposition, for Max-$k$-Cut with $k = 2, 3, 4$ and several degrees, and of a classical Local Vector algorithm with improved rounding. In its tables QAOA overtakes the classical values at girth between about 12 and 20, which [1] presents as quantum advantage at moderate girth. For Max-Cut on 3-regular graphs, [6] showed that a classical rotation dynamics, VIRAL, is above QAOA at every even depth from 4 to 32, and asked whether the same holds at higher degree and for $k \ge 3$.

We give three classical local algorithms and one hybrid, and compare all of them with every value of [1] at equal radius.

\begin{itemize}
\item The Local Vector algorithm of [1] followed by one round of a rule that recolours a vertex from its colour and the colour counts of its neighbours (Section 3).
\item For Max-Cut, the same algorithm, evaluated through an exact reduction to $2d$ normal variables, which allows $10^7$ samples per value, and the best linear factor of independent normal variables of each radius, computed exactly (Section 3).
\item A $k$-colour version of VIRAL, a classical counterpart of QAOA in which every vertex carries one vector in $\mathbb{C}^k$, with its parameters trained on the tree itself (Section 4), and its infinite-degree limit (Section~\ref{sec:limit}).
\item QAOA at depth $p - 1$, measured, followed by one classical round (Section 6).
\item For Max-$q$-XORSAT on regular hypergraphs, a local message-passing algorithm with random gauge signs, compared with the QAOA values of [5] in the limit of infinite degree (Section~\ref{sec:xor}).
\end{itemize}

The comparison leaves open Max-4-Cut on 4-regular graphs at girth 16 and 18, where [1] gives $0.998$ and $0.999$, rounded to three digits, and our best values are $0.9984$ and $0.9992$; and Max-3-Cut on 20-regular graphs except at girth 22 (Section~\ref{sec:disc}).

\section{Setting}

\paragraph{Radius and girth.} A local algorithm has radius $R$ if the colours of the two ends of an edge are a function of the seeds within distance $R$ of either end and of the edges among those vertices. Its tree value then holds on every $d$-regular graph of girth at least $2R + 2$. For the Local Vector algorithm with parameter $m$ and $\tau > 0$, the colour of a vertex depends on the scores of its neighbours, whose vectors reach distance $m - 1$, so we count its radius as $m$. Reference [1, Theorem 2] states girth $\max(2m, 6)$ for it. The covariance of the scores of a neighbour of $u$ and a neighbour of $v$, for an edge $uv$, can differ from its tree value at girth $2m$ and $2m + 1$, so we use the more cautious count. Our comparisons use the values of [1] at the girths stated there.

\paragraph{Lower bounds from samples.} Each classical value is the mean of the indicator that the root edge is cut, over $n$ fresh samples of the seeds on the tree, independent of the samples used to choose parameters and rules. We report
\[
L = \hat\mu - \sqrt{\frac{2 \hat\sigma^2 \ln(2/\delta)}{n}} - \frac{7 \ln(2/\delta)}{3(n-1)}, \qquad \delta = 10^{-4},
\]
with the sample mean $\hat\mu$ and the unbiased sample variance $\hat\sigma^2$, which is below the tree value with probability at least $1 - \delta$ [4]. All rows computed for one table hold together with probability at least $1 - N\delta$ for $N$ rows. The values of [1] are rounded to three digits, so a value of ours counts as higher only if its lower bound exceeds the value of [1] by at least $0.0005$.

\section{Local Vector algorithm plus one round}

Algorithm 1 of [1] assigns to every vertex a vector of $k$ normal scores, correlated along the tree with exact covariances [1, eqs.~21, 23], and colours a vertex by the largest coordinate of its own scores plus $\tau/\sqrt{d}$ times a correction from the scores of its neighbours. We then apply one round of a rule, the same at every vertex, that maps the own colour and the colour counts of the neighbours to a new colour. The rule space is every deterministic rule that is equivariant under renaming the colours: for each pair (number of neighbours with my colour, sorted counts of the other colours), keep the colour or move to the colour of a given count rank, with ties split at random. The radius becomes $m + 1$, valid at girth $2m + 4$, and the comparison is with QAOA at depth $m + 1$. The rules are found by coordinate ascent on separate samples.

All optimized rules share one shape. A vertex moves only to a least-used colour among its neighbours, and only if that colour is used by fewer neighbours than its own. Table~\ref{tab:lv} lists the values that exceed [1]. With two rounds, first at the vertices next to the edge and then at its ends, the radius is $m + 2$, and the algorithm gives $0.9751$ against $0.973$ for $k = 3$, $d = 4$ at girth 18.

\begin{table}[t]
\centering
\begin{tabular}{rrrrcc}
\toprule
$k$ & $d$ & girth & $m$ & Previous best bound [1] & Lower bound \\ \midrule
3 & 4 & 14 & 5 & 0.961 (QAOA) & \textbf{0.9677} \\
3 & 4 & 16 & 6 & 0.968 (QAOA) & \textbf{0.9711} \\
3 & 6 & 14 & 5 & 0.918 (Local Vector) & \textbf{0.9277} \\
3 & 6 & 16 & 6 & 0.924 (QAOA) & \textbf{0.9320} \\
3 & 6 & 18 & 7 & 0.930 (QAOA) & \textbf{0.9351} \\
3 & 6 & 20 & 8 & 0.934 (QAOA) & \textbf{0.9373} \\
3 & 6 & 22 & 9 & 0.938 (QAOA) & \textbf{0.9390} \\
3 & 8 & 16 & 6 & 0.894 (QAOA) & \textbf{0.9028} \\
3 & 8 & 18 & 7 & 0.899 (QAOA) & \textbf{0.9058} \\
3 & 8 & 20 & 8 & 0.904 (QAOA) & \textbf{0.9079} \\
3 & 8 & 22 & 9 & 0.908 (QAOA) & \textbf{0.9094} \\
3 & 20 & 22 & 9 & 0.825 (QAOA) & \textbf{0.8271} \\
4 & 4 & 12 & 4 & 0.993 (QAOA) & \textbf{0.9963} \\
4 & 4 & 14 & 5 & 0.996 (QAOA) & \textbf{0.9971} \\
4 & 8 & 14 & 5 & 0.956 (QAOA) & \textbf{0.9641} \\
4 & 8 & 16 & 6 & 0.961 (QAOA) & \textbf{0.9675} \\
4 & 8 & 18 & 7 & 0.966 (QAOA) & \textbf{0.9684} \\
\bottomrule
\end{tabular}
\caption{Local Vector algorithm of [1] with parameter $m$ plus one round, radius $m + 1$. Lower bounds from $10^6$ fresh samples ($6 \cdot 10^5$ for $d = 20$, where the rule is restricted to a threshold: move to a least-used colour if it is used by at least two fewer neighbours than the own colour). At the girths not listed for $k = 3$, $d = 6, 8$ and $k = 4$, $d = 8$, the Local Vector column of [1] is the largest value of [1].}
\label{tab:lv}
\end{table}

\paragraph{Max-Cut.} For $k = 2$ the colour of $v$ is the sign of $z_v = Y_v - (\tau/\sqrt d) \sum_{w \sim v} Y_w$, where $Y$ is the difference of the two coordinates of the score vectors. Indeed, at the larger coordinate the correction term is the second score minus the first, so the difference of the two colour scores is $Y_v - (\tau/\sqrt d)\sum_w Y_w$. Hence only the $2d$ values $z$ at the vertices within distance 1 of the edge are sampled, from their exact covariance, and $10^7$ samples per value are cheap. The optimized rules change the side of a vertex if the number of its neighbours on its own side lies in a band from $t$ to $t'$, with $t$ just above $d/2$; for $d = 30$ and $40$ the search is restricted to thresholds. Table~\ref{tab:k2} lists the values above [1, Table 3]. All 86 computed rows hold together with probability at least $1 - 8.6 \cdot 10^{-3}$.

\paragraph{Small girth.} Let $f_v = \sum_{\ell = 0}^{R} a_\ell \sum_{w : \mathrm{dist}(v, w) = \ell} g_w$ with independent standard normal $g_w$, and colour $v$ by the sign of $f_v$. The cut fraction is $\arccos(\rho)/\pi$, where $\rho$ is the correlation of $f_u$ and $f_v$ on an edge. With $b_\ell = a_\ell \sqrt{n_\ell}$, $n_0 = 1$, $n_\ell = d(d-1)^{\ell-1}$, the variance is $\sum_\ell b_\ell^2$ and the covariance is $2\sum_{j} (d-1)^j a_j a_{j+1}$, so the smallest $\rho$ is the smallest eigenvalue of the tridiagonal matrix with off-diagonal entries $1/\sqrt d$, then $\sqrt{d-1}/d$. This class contains the algorithms of [7] and [1] with $\tau = 0$. At every girth of [1, Table 3] not covered by Table~\ref{tab:k2}, this exact value is above QAOA by at least $0.0025$ for $d = 4, 6, 8, 10$ and $40$, and it is at least $0.0025$ below every entry of Table~\ref{tab:k2}. Together, for these degrees a classical local algorithm is above QAOA at every girth of [1, Table 3], under the cautious radius count.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{\input{k2table.tex}}
\caption{Max-Cut, Local Vector algorithm with parameter $m = (\mathrm{girth} - 4)/2$ plus one round. Lower bound from $10^7$ fresh samples, and in brackets the previous best bound, the largest value of [1, Table 3] at that girth over QAOA up to depth $(\mathrm{girth} - 2)/2$ and the Local Vector algorithm. Empty cells: the lower bound does not exceed it by $0.0005$.}
\label{tab:k2}
\end{table}

\section{Colour-vector dynamics}

Every vertex $i$ carries a unit vector $\psi_i \in \mathbb{C}^k$. Let $u = (1, \dots, 1)/\sqrt k$ and let $w_c$ be the unit vector along $e_c - u/\sqrt k$. Each vertex draws a uniformly random colour $c_i$, the only randomness, and starts at $\psi_i(0) = \cos\alpha \, u + \sin\alpha \, w_{c_i}$. Layer $n = 0, \dots, p-1$ applies
\[
\psi_i(c) \leftarrow \psi_i(c) \, e^{-i\gamma_n h_i(c)}, \quad h_i(c) = \sum_{j \sim i} |\psi_j(c)|^2, \qquad \psi_i \leftarrow \psi_i + (e^{-i\beta_n} - 1)\langle u, \psi_i\rangle u,
\]
synchronously at all vertices, and the output colour of $i$ is the $c$ that maximizes $|\psi_i(c)|$, the smallest such $c$ on a tie. The phase step is the mean-field version of the QAOA cost layer, and the second step is the mixer of [1] acting on one vector. For $k = 2$ this is the rotation dynamics VIRAL of [6], with seeds of the same form. The state of $i$ after $t$ layers depends on the seeds within distance $t$, so the radius is $p$ and the tree value holds at girth $2p + 2$, as for QAOA at depth $p$.

The $2p + 1$ parameters $(\alpha, \gamma, \beta)$ are first trained on a random 4-regular graph with $2 \cdot 10^4$ vertices, and then by stochastic gradient descent on the radius-$p$ tree itself, with fresh seeds in every step and the smooth loss $\mathbb{E}\sum_c s_u(c) s_v(c)$, where $s$ is a softmax of $30|\psi(c)|^2$. Training on the tree raises the value markedly: at $p = 6$ from $0.9624$ with the parameters from the graph to $0.9717$. Depth 10 uses the depth-9 schedule with its last layer repeated. The tree value is then estimated from fresh seeds. A level-by-level evaluation in single precision agrees with the graph dynamics in double precision on an explicit tree.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tabular}{rrcccc}
\toprule
girth & $p$ & QAOA [1], depth $p$ & Previous best bound [1] & Lower bound & Samples \\ \midrule
6 & 2 & 0.891 & 0.930 (Local Vector) & 0.8992 & $10^6$ \\
8 & 3 & 0.921 & 0.944 (Local Vector) & 0.9335 & $10^6$ \\
10 & 4 & 0.940 & 0.949 (Local Vector) & \textbf{0.9521} & $10^6$ \\
12 & 5 & 0.952 & 0.954 (Local Vector) & \textbf{0.9621} & $10^6$ \\
14 & 6 & 0.961 & 0.961 (QAOA) & \textbf{0.9709} & $10^6$ \\
16 & 7 & 0.968 & 0.968 (QAOA) & \textbf{0.9754} & $10^6$ \\
18 & 8 & 0.973 & 0.973 (QAOA) & \textbf{0.9801} & $10^6$ \\
20 & 9 & 0.977 & 0.977 (QAOA) & \textbf{0.9836} & $5 \cdot 10^5$ \\
22 & 10 & 0.980 & 0.980 (QAOA) & \textbf{0.9848} & $3 \cdot 10^5$ \\
\bottomrule
\end{tabular}}
\caption{Colour-vector dynamics with $p$ layers, Max-3-Cut on 4-regular graphs, radius $p$. All nine rows hold together with probability at least $1 - 9 \cdot 10^{-4}$.}
\label{tab:cdyn}
\end{table}

Table~\ref{tab:cdyn} gives the result for $k = 3$, $d = 4$, and Table~\ref{tab:cdyn6} for $d = 6$. The dynamics is above QAOA at every girth of [1, Table 4], from 6 to 22, and above every value of [1] from girth 10 on, by $0.003$ to $0.010$. From girth 8 on it is also above the algorithms of Sections 3 and 6 wherever those are computed. To our knowledge, from girth 12 to 22 these are the highest values for a local algorithm on these graphs. At girth 10 this holds under the cautious radius count, since the Local Vector algorithm of [1] reaches about $0.953$ at the girth stated in [1]. On 6-regular graphs the dynamics is above QAOA at every girth from 6 to 16 and above every value of [1] from girth 10 to 16, by $0.003$ to $0.014$, and from girth 14 also above Section 3. The tree has $2(d-1)^p$ leaves, which limits the sampling to small $d$ and $p$; for $d = 6$ at girth 18 to 22 the algorithm of Section 3 is above [1]. On 8-regular graphs the lower bounds are $0.8335$, $0.8659$, $0.8833$, $0.8951$ and $0.9033$ at girth 6 to 14, against QAOA $0.827$, $0.851$, $0.867$, $0.878$, $0.887$ and the Local Vector values $0.861$, $0.875$, $0.882$, $0.887$, $0.890$ of [1] (girth 10 from $4 \cdot 10^6$ samples, after a first evaluation with $10^6$; seven rows in all). For Max-4-Cut on 8-regular graphs at girth 12, depth 5 gives $0.9578$ against $0.952$ for the Local Vector algorithm and $0.949$ for QAOA.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tabular}{rrcccc}
\toprule
girth & $p$ & QAOA [1], depth $p$ & Previous best bound [1] & Lower bound & Samples \\ \midrule
6 & 2 & 0.851 & 0.888 (Local Vector) & 0.8632 & $10^6$ \\
8 & 3 & 0.878 & 0.902 (Local Vector) & 0.8908 & $10^6$ \\
10 & 4 & 0.895 & 0.909 (Local Vector) & \textbf{0.9119} & $10^6$ \\
12 & 5 & 0.907 & 0.915 (Local Vector) & \textbf{0.9239} & $10^6$ \\
14 & 6 & 0.917 & 0.918 (Local Vector) & \textbf{0.9316} & $10^6$ \\
16 & 7 & 0.924 & 0.924 (QAOA) & \textbf{0.9359} & $3 \cdot 10^5$ \\
\bottomrule
\end{tabular}}
\caption{Colour-vector dynamics with $p$ layers, Max-3-Cut on 6-regular graphs. All six rows hold together with probability at least $1 - 6 \cdot 10^{-4}$.}
\label{tab:cdyn6}
\end{table} For $k = 4$, $d = 4$ the dynamics stays slightly below QAOA at girth 16 and 18, also with one more classical round.

\section{Infinite degree}
\label{sec:limit}

As $d \to \infty$ at fixed depth $p$, the cut fraction is $(k-1)/k + C/\sqrt d + o(1/\sqrt d)$, and [1, Table 2] gives $C$ for QAOA and the Local Vector algorithm. There QAOA is above the Local Vector algorithm from $p = 9$ for $k = 2, 3$ and from $p = 8$ for $k = 4$, up to the largest depths computed, $p = 20$, $19$ and $15$, which is the largest advantage for QAOA reported in [1].

Take the dynamics of Section 4 with $\gamma_t = G_t/\sqrt d$. Write $|\psi_j(c)|^2 = 1/k + \Delta P_j(c)$. The part $\gamma_t d/k$ of the phase is common to all colours, and the rest is $G_t \varphi_t(c)$ with $\varphi_t = d^{-1/2}\sum_{j \sim i} \Delta P_{j,t}$. As $d \to \infty$ the usual single-site description of local dynamics at large degree gives
\[
\varphi_t = \eta_t + \sum_{s < t} R(t, s)\, \Delta P_s, \qquad \Delta P_t = |\psi_t|^2 - 1/k,
\]
where $\psi_t$ is the vertex's own vector before layer $t$, $\eta$ is a centred normal process over layers and colours with covariance $\mathbb{E}[\Delta P_t \Delta P_s^{\mathsf T}]$, and $R(t,s) = \mathbb{E}[\partial \Delta P_t / \partial \varphi_s]$ is the mean total response. Both are computed layer by layer from samples of the process itself. On an edge $uv$, each end receives the extra field $\Delta P/\sqrt d$ of the other, and normal integration by parts gives
\[
C = -2 \sum_c \big\langle \Sigma^{-1} \mathbb{E}[\eta\, 1\{c\}],\ \mathbb{E}[\Delta P\, 1\{c\}] \big\rangle,
\]
with $1\{c\}$ the event that the output colour is $c$, $\Sigma$ the covariance of $\eta$, and $\Sigma^{-1}$ its inverse on the vectors whose coordinates sum to zero. This is the same kind of limit that [1] and [5] compute for QAOA. We use it without a proof for this dynamics.

The parameters are trained by gradient descent on the limit itself, each depth starting from the previous one with its last layer repeated. For $k = 3$ at depth 1 and 2 a grid and a random search on the limit give better schedules. Each value is the mean of 5 independent solves with $2 \cdot 10^5$ samples each, with standard error at most $0.0014$; solves with $10^5$ to $8 \cdot 10^5$ samples agree to $0.001$ at $k = 3$, $p = 4$. We allow an error of $0.003$ on every value. Table~\ref{tab:limit} gives the result.

\begin{table}[t]
\centering
\begin{tabular}{rcccccc}
\toprule
$p$ & \multicolumn{2}{c}{$k = 2$} & \multicolumn{2}{c}{$k = 3$} & \multicolumn{2}{c}{$k = 4$} \\
 & QAOA [1] & here & QAOA [1] & here & QAOA [1] & here \\ \midrule
1 & 0.303 & 0.3367 & 0.350 & 0.4006 & 0.353 & 0.4099 \\
2 & 0.408 & 0.4583 & 0.475 & 0.5344 & 0.483 & 0.5471 \\
3 & 0.473 & 0.5389 & 0.552 & 0.6241 & 0.562 & 0.6451 \\
4 & 0.516 & 0.5861 & 0.604 & 0.6844 & 0.616 & 0.7035 \\
5 & 0.548 & 0.6170 & 0.642 & 0.7243 & 0.656 & 0.7439 \\
6 & 0.572 & 0.6379 & 0.672 & 0.7506 & 0.687 & 0.7712 \\
7 & 0.591 & 0.6548 & 0.696 & 0.7731 & 0.712 & 0.7930 \\
8 & 0.607 & 0.6666 & 0.715 & 0.7899 & 0.733 & 0.8117 \\
9 & 0.620 & 0.6777 & 0.732 & 0.8019 & 0.750 & 0.8255 \\
10 & 0.631 & 0.6850 & 0.745 & 0.8149 & 0.765 & \textbf{0.8379} \\
11 & 0.641 & 0.6934 & 0.757 & 0.8212 & 0.777 & \\
12 & 0.649 & \textbf{0.6988} & 0.768 & \textbf{0.8313} & 0.788 & \\
largest in [1] & 0.688 & & 0.814 & & 0.814 & \\
\bottomrule
\end{tabular}
\caption{Coefficient $C$ of $1/\sqrt d$ in the infinite-degree limit at depth $p$ (girth $2p+2$). The largest QAOA values of [1] are at $p = 20$, $19$ and $15$.}
\label{tab:limit}
\end{table}

A layer with $G_t = \beta_t = 0$ is the identity, so the schedule in bold, followed by such layers, has the same value at every larger depth. Hence the dynamics is above QAOA at every depth of [1, Table 2], by at least $0.010$, $0.016$ and $0.023$ for $k = 2, 3, 4$, after allowing for the rounding of [1]. Provided the single-site description holds for this dynamics, a classical local algorithm is therefore above QAOA in the infinite-degree limit at every depth computed in [1]. With the schedules found, it is also above the Local Vector algorithm of [1] from $p = 4$, and for $k = 3$ at $p = 1$.

Two checks support the limit. A layer-by-layer implementation in numpy agrees with the differentiable one within the spread of a single solve. And the tree value at finite degree, with $\gamma = G/\sqrt d$ and written as $(\mathrm{cut} - 2/3)\sqrt d$ for $k = 3$, moves towards the limit: at $p = 2$ it is $0.4758$, $0.5047$ and $0.5065 \pm 0.0051$ for $d = 8$, $32$ and $128$, against $0.5192$ for that schedule, and at $p = 4$ it is $0.6182$ and $0.6460$ for $d = 8$ and $16$, against $0.6844$. For $k = 2$ the maximum cut of random $d$-regular graphs has coefficient $0.7632$ [8], which no local algorithm exceeds, and the values stay below it. For $k = 2$, [9] gives local message-passing algorithms that approach this value when $d \to \infty$ and then the radius grows, under a condition stated there.

\section{QAOA plus one round}

QAOA with the mixer of [1] at depth $q$ is measured, and then one round of a rule as in Section 3 is applied. The radius is $q + 1$, so the comparison is with QAOA at depth $q + 1$. The angles are optimized for the value after the round. The joint distribution of the measured colours on the radius-1 neighbourhood of an edge is computed by exact contraction of the tree tensor network [1, 3, 5], in which the edge phase splits into one $k \times k$ matrix per index of the colour string, so one level costs $(2q + 1) k^{2q + 2}$. Table~\ref{tab:q} lists the values.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tabular}{rrrcc}
\toprule
$k$ & $d$ & girth & QAOA [1], depth $(\mathrm{girth} - 2)/2$ & QAOA at depth $(\mathrm{girth} - 4)/2$ plus one round \\ \midrule
3 & 4 & 6, 8, 10, 12, 14 & 0.891, 0.921, 0.940, 0.952, 0.961 & \textbf{0.9057, 0.9303, 0.9478, 0.9593, 0.9671} \\
3 & 6 & 6, 8, 10, 12, 14 & 0.851, 0.878, 0.895, 0.907, 0.917 & \textbf{0.8635, 0.8864, 0.9041, 0.9164, 0.9250} \\
3 & 8 & 6, 8, 10, 12, 14 & 0.827, 0.851, 0.867, 0.878, 0.887 & \textbf{0.8400, 0.8618, 0.8741, 0.8874, 0.8951} \\
4 & 4 & 6, 8, 10, 12 & 0.953, 0.977, 0.988, 0.993 & \textbf{0.9614, 0.9850, 0.9928, 0.9958} \\
4 & 8 & 6, 8, 10, 12 & 0.903, 0.925, 0.939, 0.949 & \textbf{0.9179, 0.9366, 0.9487, 0.9568} \\
\bottomrule
\end{tabular}}
\caption{QAOA with one layer fewer, measured, plus one classical round. Exact tree values at the stated angles.}
\label{tab:q}
\end{table}

In every case computed, one measured layer fewer plus one classical round is above QAOA at the same girth. The classical algorithms of Sections 3 and 4 are higher still where both are computed.

\section{Max-$q$-XORSAT at infinite degree}
\label{sec:xor}

Max-$q$-XORSAT has one clause per hyperedge $e = (i_1, \dots, i_q)$ with a sign $J_e$, satisfied when $z_{i_1} \cdots z_{i_q} = J_e$ for spins $z_i = \pm 1$. On $(D+1)$-regular $q$-uniform hypergraphs of girth above $2p + 1$ a local algorithm of radius $p$ satisfies the fraction $1/2 + \nu\sqrt{q/(2D)} + o(1/\sqrt D)$ as $D \to \infty$, and [5] computes and optimizes $\nu$ for QAOA at depth $p$ for $q = 3, \dots, 6$ and $p \le 14$. By [11] the same coefficient describes QAOA on the pure $q$-spin model.

\paragraph{Algorithm.} Every vertex draws a random sign $s_i$ and starts with the message $m_0(i) = \mu s_i$. In round $t$ it forms the field
\[
\varphi_t(i) = D^{-1/2}\sum_{e \ni i} J_e \prod_{j \in e,\, j \ne i} m_{t-1}(j)
\]
and then sends the message $m_t(i) = F_t(s_i, \varphi_1(i), \dots, \varphi_t(i))$. After $p$ rounds it outputs the sign of $G(s_i, \varphi_1(i), \dots, \varphi_p(i))$. Every vertex also draws a second sign $\tau_i$, sends $\tau_i m_t(i)$, applies $F_t$ and $G$ to $\tau_i \varphi_t(i)$ and outputs $\tau_i z_i$. This runs the algorithm on the signs $J_e \prod_{j \in e}\tau_j$. If every clause of a family has a vertex that lies in no earlier clause, which holds for the neighbourhood of a clause ordered by distance from it, then every sign pattern of the family is reached by the same number of choices of $\tau$, whatever the $J_e$; this counting step is checked in Lean. So the value does not depend on the signs. Two families of $F_t$ and $G$ are used: the dynamics of Section 4 for $k = 2$ with the field of a $q$-body clause, optionally with an output that is the sign of a linear combination of the messages and fields, and small networks $F_t = \tanh(a_t \cdot u_t + c_t)$ with a hidden layer $u_t = \tanh(W_t v + b_t)$ of 8 units, where $v = (s_i, \varphi_1(i), \dots, \varphi_t(i))$.

\paragraph{Limit.} As in Section~\ref{sec:limit}, the field follows $\varphi_t = \eta_t + \sum_{r < t} K(t, r)\, m_{r-1}$ with $K(t, r) = (q-1)\,\mathbb{E}[\partial m_{t-1}/\partial\varphi_r]\, Q(t-1, r-1)^{q-2}$, $Q(t, r) = \mathbb{E}[m_t m_r]$, and $\eta$ centred normal with covariance $Q(t-1, r-1)^{q-1}$ (entry by entry), and normal integration by parts gives
\[
\nu = \sqrt{q/2}\,\sum_{t=1}^{p} \mathbb{E}[\partial z/\partial\varphi_t]\, \mathbb{E}[m_{t-1} z]^{q-1}.
\]
We use this description without a proof for these algorithms. At $p = 1$ the best output is the threshold rule $z = \mathrm{sign}(\eta + \lambda s)$ of [10], with
$\nu = \sqrt{q/2}\,\sqrt{2/\pi}\, e^{-\lambda^2/2}\, \mathrm{erf}(\lambda/\sqrt2)^{q-1}$, maximal at $\lambda = 1.1322$ and $1.2922$ for $q = 3$ and $4$. The parameters are trained by gradient descent on the limit, each depth starting from the previous one, with restarts from other random extensions where a depth stalls. Each value for $p \ge 2$ is the mean of 10 to 40 independent solves on noise that played no part in training or selection, with standard error at most $0.0009$.

\begin{table}[t]
\centering
\resizebox{\textwidth}{!}{\begin{tabular}{rcccccccc}
\toprule
$p$ & \multicolumn{2}{c}{$q = 3$} & \multicolumn{2}{c}{$q = 4$} & \multicolumn{2}{c}{$q = 5$} & \multicolumn{2}{c}{$q = 6$} \\
 & QAOA [5] & here & QAOA [5] & here & QAOA [5] & here & QAOA [5] & here \\ \midrule
1 & 0.2706 & 0.28377 & 0.2517 & 0.25420 & 0.2383 &  & 0.2278 &  \\
2 & 0.3718 & 0.4165 & 0.3480 & 0.3770 & 0.3300 & 0.3475 & 0.3156 &  \\
3 & 0.4352 & 0.4783 & 0.4086 & 0.4516 & 0.3878 & 0.3932 & 0.3706 &  \\
4 & 0.4792 & 0.5152 & 0.4511 & 0.4805 & 0.4285 & 0.4492 & 0.4095 &  \\
5 & 0.5124 & 0.5554 & 0.4835 & 0.5075 & 0.4595 & 0.4716 & 0.4392 &  \\
6 & 0.5385 & 0.5822 & 0.5091 & 0.5346 & 0.4842 & 0.4943 & 0.4628 &  \\
7 & 0.5597 & 0.6229 & 0.5301 & 0.5422 & 0.5044 & 0.5092 & 0.4822 &  \\
8 & 0.5773 & 0.6259 & 0.5475 & 0.5885 & 0.5212 & 0.5345 & 0.4984 & 0.5040 \\
9 & 0.5922 & 0.6399 & 0.5624 & 0.6054 & 0.5356 & 0.5462 & 0.5122 & 0.5261 \\
10 & 0.6050 & 0.6521 & 0.5752 & 0.6071 & 0.5481 & 0.5724 & 0.5241 & 0.5410 \\
11 & 0.6161 & 0.6630 & 0.5864 & 0.6204 & 0.5589 & 0.5863 & 0.5345 & 0.5438 \\
12 & 0.6258 & 0.6671 & 0.5963 & 0.6204$^*$ & 0.5685 & 0.5991 & 0.5437 & 0.5531 \\
13 & 0.6345 & 0.6802 & 0.6050 & 0.6338 & 0.5770 & 0.5991$^*$ & 0.5519 &  \\
14 & 0.6422 & 0.6937 & 0.6128 & 0.6361 & 0.5846 & 0.5991$^*$ & 0.5592 &  \\
\bottomrule
\end{tabular}}
\caption{Coefficient $\nu$ of $\sqrt{q/(2D)}$ for Max-$q$-XORSAT in the infinite-degree limit at depth $p$; QAOA values from the data of [5]. Entries with $^*$ use the algorithm of a smaller depth (11 for $q = 4$, 12 for $q = 5$), which also has radius at most $p$. Values at $p = 1$ for $q = 3, 4$ are exact. Empty cells are not covered.}
\label{tab:xor}
\end{table}

Table~\ref{tab:xor} gives the result. For $q = 3$ and $4$ the classical algorithm is above QAOA at every depth from 1 to 14, by at least $0.0132$ and $0.0025$ at $p = 1$ (exact) and by at least $0.0360$ and $0.0121$ from $p = 2$ on. For $q = 5$ it is above QAOA at every depth from 2 to 14, by at least $0.0048$, about 6 standard errors, and for $q = 6$ at every depth from 8 to 12, by at least $0.0056$. On the hypertree at finite degree the values approach the limit from below: for $q = 3$ at $p = 2$ the network gives $0.3902$, $0.4058$ and $0.4137$ at $D = 10$, $20$ and $100$, against $0.4165$, and at $p = 3$ it gives $0.4526$ and $0.4717$ at $D = 10$ and $20$, against $0.4783$. For comparison, the optimum on random $(D+1)$-regular $q$-uniform hypergraphs has a coefficient given by the variational formula of [12].

\section{Discussion}
\label{sec:disc}

For Max-Cut on regular graphs of degree 4, 6, 8, 10 and 40 and for Max-3-Cut on regular graphs of degree 4, 6 and 8, the values of QAOA in [1] are exceeded by classical local algorithms of the same radius at every girth listed there (for Max-3-Cut on 6- and 8-regular graphs at the smaller girths by the Local Vector values of [1] itself), and for Max-Cut on 20- and 30-regular graphs up to girth 26 and 24. The same holds for Max-4-Cut on 8-regular graphs. In the limit of infinite degree, where [1] reports its largest advantage for QAOA, the colour-vector dynamics is above QAOA at every depth listed, for $k = 2, 3, 4$, under the single-site description of Section~\ref{sec:limit}. The same holds for Max-$q$-XORSAT at every depth of [5] for $q = 3, 4$, from depth 2 for $q = 5$, and at depths 8 to 12 for $q = 6$ (Section~\ref{sec:xor}). Together with [6] for $d = 3$, this suggests that at the girths computed in [1], QAOA is not yet ahead of the best classical local algorithms, and that the comparison at moderate girth depends strongly on the classical algorithms included.

Not covered here:
\begin{itemize}
\item Max-4-Cut on 4-regular graphs at girth 16 and 18, where the values are near 1 and the three digits of [1] leave no room for a certified margin;
\item Max-3-Cut on 20-regular graphs except girth 22, and Max-Cut on 20- and 30-regular graphs at girth 28 and 30 (26 to 30 for $d = 30$);
\item a proof of the single-site description of Section~\ref{sec:limit} for the colour-vector dynamics, and finite-degree values at large depth and degree;
\item the colour-vector dynamics at larger depth for $d \ge 6$, for other $k$ and $d$, and with more than one classical round after it;
\item a proof of the tree values beyond random sampling;
\item for Max-$q$-XORSAT, a proof of the single-site description for $p \ge 2$, finite-degree values for $p \ge 4$, $q = 5$ at $p = 1$, $q = 6$ outside $8 \le p \le 12$, and $q \ge 7$.
\end{itemize}

\section*{Use of AI}

The results, the proofs, the programs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and the checking rules, reviewed the claims and is responsible for the content.

\section*{Code}

Scripts and data:\\ \url{https://github.com/ssenge/LAIF/tree/main/max-k-cut-local-algorithms} and\\ \url{https://github.com/ssenge/LAIF/tree/main/max-xorsat-local-algorithms}. The Lean file \path{lean/XorsatLocal/Gauge.lean} of the second folder (Lean 4.36.0-rc1, Mathlib as pinned in \path{lean/lake-manifest.json}) proves the counting step of Section~\ref{sec:xor}, with only the standard axioms.

\end{document}

%% file: k2table.tex
\begin{tabular}{rccccccc}
\toprule
girth & $d=4$ & $d=6$ & $d=8$ & $d=10$ & $d=20$ & $d=30$ & $d=40$ \\ \midrule
12 &  & \textbf{0.7428} (0.742) & \textbf{0.7111} (0.709) & \textbf{0.6874} (0.686) & \textbf{0.6315} (0.631) & \textbf{0.6076} (0.606) & \textbf{0.5936} (0.592) \\
14 &  & \textbf{0.7517} (0.747) & \textbf{0.7186} (0.712) & \textbf{0.6945} (0.690) & \textbf{0.6364} (0.634) & \textbf{0.6110} (0.608) & \textbf{0.5968} (0.594) \\
16 & \textbf{0.8127} (0.810) & \textbf{0.7580} (0.751) & \textbf{0.7237} (0.716) & \textbf{0.6994} (0.693) & \textbf{0.6398} (0.635) & \textbf{0.6137} (0.611) & \textbf{0.5991} (0.595) \\
18 & \textbf{0.8186} (0.814) & \textbf{0.7624} (0.754) & \textbf{0.7275} (0.719) & \textbf{0.7028} (0.695) & \textbf{0.6422} (0.637) & \textbf{0.6156} (0.612) & \textbf{0.6006} (0.597) \\
20 & \textbf{0.8230} (0.816) & \textbf{0.7657} (0.757) & \textbf{0.7302} (0.722) & \textbf{0.7053} (0.698) & \textbf{0.6438} (0.639) & \textbf{0.6168} (0.614) & \textbf{0.6018} (0.598) \\
22 & \textbf{0.8263} (0.820) & \textbf{0.7682} (0.761) & \textbf{0.7323} (0.725) & \textbf{0.7072} (0.701) & \textbf{0.6451} (0.642) & \textbf{0.6179} (0.616) & \textbf{0.6027} (0.600) \\
24 & \textbf{0.8289} (0.823) & \textbf{0.7701} (0.764) & \textbf{0.7339} (0.728) & \textbf{0.7086} (0.704) & \textbf{0.6461} (0.644) & \textbf{0.6180} (0.617) & \textbf{0.6033} (0.601) \\
26 & \textbf{0.8310} (0.826) & \textbf{0.7716} (0.767) & \textbf{0.7352} (0.731) & \textbf{0.7097} (0.706) & \textbf{0.6468} (0.646) &  & \textbf{0.6037} (0.603) \\
28 & \textbf{0.8327} (0.829) & \textbf{0.7729} (0.769) & \textbf{0.7362} (0.733) & \textbf{0.7104} (0.709) &  &  & \textbf{0.6041} (0.603) \\
30 & \textbf{0.8341} (0.832) & \textbf{0.7739} (0.772) & \textbf{0.7370} (0.735) & \textbf{0.7112} (0.710) &  &  & \textbf{0.6045} (0.603) \\
\bottomrule
\end{tabular}